\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm,top=27mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=MidnightBlue,
  citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={On common bases and the toric ideals of matroids},
  pdfauthor={Michał Lasoń and Mateusz Michałek}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=1pt,topsep=3pt}
\newcommand{\Class}{\mathcal C}
\newcommand{\W}{\mathsf W}
\newcommand{\B}{\mathsf B}
\newcommand{\one}{\mathbf 1}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\initial}{\operatorname{in}}
\newcommand{\lexlt}{<_{\mathrm{lex}}}

\title{Common bases and the toric ideals of matroids}
\author{Micha{\l} Laso\'n}
\address{Institute of Mathematics of the Polish Academy of Sciences,
ul.~\'Sniadeckich~8, 00-656 Warszawa, Poland}
\email{michalason@gmail.com}
\author{Mateusz Micha{\l}ek}
\address{University of Konstanz, Fach D 197, 78457 Konstanz, Germany}
\email{mateusz.michalek@uni-konstanz.de}
\thanks{Micha{\l} Laso\'n was supported by grant no.\ 2019/34/E/ST1/00087 from National Science Centre, Poland.}
\thanks{Mateusz Micha{\l}ek was supported by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation), project number 580118961.}
\date{}

\begin{document}

\begin{abstract}
We reduce White's conjecture on quadratic generation of matroid toric
ideals to cubics. We study when partitions of two deletions into $k$
bases can share a basis. A Fibonacci bound on the least rank where
this fails gives a logarithmic bound on the degrees of generators.
A half-integral common basis always exists. For degree reverse
lexicographic orders induced by orders of the ground set we prove the
sharp Gr\"obner basis bound $r+1$ in rank $r\ge2$.
\end{abstract}
\maketitle

\section{Introduction}

Assign a variable $y_B$ to each basis $B$ of a finite matroid $M$
on $E$. Over a field $\mathbb K$ consider the homomorphism
\[
  S_M=\mathbb K[y_B:B\text{ a basis of }M]\longrightarrow
  \mathbb K[t,x_e:e\in E],\qquad y_B\longmapsto t\prod_{e\in B}x_e .
\]
Its kernel is the \emph{toric ideal} $I_M$ of $M$. The variable $t$
is needed only in rank zero. White conjectured that any two multisets
of $k$ bases with the same multiset union are connected by replacing
two bases at a time, preserving this union
\cite[Conjecture~12, $\mathrm{TE}(3)$]{White}. In algebraic terms,
$I_M$ is conjectured to be generated by quadrics
\cite[Conjecture~2.18]{Sturmfels}.
A stronger version permits only \emph{symmetric exchanges}, swapping
one element from each basis. We showed that the corresponding quadrics
generate $I_M$ up to saturation~\cite[Theorem~3]{LM}. Larson found a matroid
for which they fail to generate $I_M$~\cite[Theorem~1.5]{Larson}.

For $k\ge3$ form the \emph{$k$-base graph} by taking one vertex
per unordered partition of $E$ into $k$ bases, joining partitions
with a basis in common. In rank zero we allow empty parts. Denote by
$\W_k$ the assertion that every nonempty $k$-base graph is connected.
Blasiak~\cite[Proposition~2.1]{Blasiak} reduced White's conjecture
to $\W_k$ for all $k\ge3$. We reduce it to $\W_3$.

\begin{theorem}\label{thm:three}
For each $r\ge1$ the following conditions are equivalent.
\begin{enumerate}
\item The toric ideal of every matroid of rank at most $r$ is generated by quadrics.
\item In rank $r$ every cubic in a matroid toric ideal belongs to the ideal
generated by its quadrics.
\item $\W_3$ holds in rank $r$.
\end{enumerate}
\end{theorem}

Thus in rank at most $r$ one need only consider matroids on $3r$
elements. A failure of quadratic generation would give a minimal
cubic generator, possibly for a different matroid. Ercan proved that
the first degree of failure among all matroids would be four or an odd
prime and gave a reduction to cubics and certain marked graphs
\cite[Theorem~20.2 and Corollary~20.8]{Ercan}.

To pass from $k$ to $k+1$ bases we use a conjecture of the first
author~\cite[Conjecture~2.5]{Lason}. A \emph{$k$-pair} $(M;x,y)$,
$k\ge2$, is a matroid $M$ with distinct marks $x,y$ such that both
$E-x$ and $E-y$ partition into $k$ bases of $M$. A \emph{common
basis} occurs in a partition of each set. Write $\B_k$ for the
assertion that every $k$-pair has a common basis. We put
$U=E\setminus\{x,y\}$ and write $E-x=E\setminus\{x\}$, $U+x=U\cup\{x\}$.

We prove the implications
\[
                  \W_k\ \Longrightarrow\ \B_k\
                  \Longrightarrow\ \W_{k+1}\qquad(k\ge3).
\]
For the first we replace the two distinguished elements by a third
point on their line. For the second we choose bases in different
components as close as possible. A shortest cycle of exchanges then
splits the problem into $k$-pairs in minors. This argument also gives
$\B_2\Rightarrow\W_3$, although $\B_2$ fails already in rank four
\cite{Kang}.

One can also pass directly from $\B_k$ to $\B_{k+1}$. This is useful
in classes where we cannot add a point on a prescribed line.
Recall that minors are obtained by deletions and contractions.
We write $M|Z$ for the restriction of $M$ to $Z\subseteq E$.
A basis of the contraction $M/Z$ is a subset of $E\setminus Z$
which completes a basis of $M|Z$ to a basis of $M$. It then completes
every basis of $M|Z$.

\begin{theorem}\label{thm:one}
Let $\Class$ be a class of matroids closed under minors and adding
parallel elements. If $\B_d$ holds in $\Class$ for some $d\ge2$, then
$\B_k$ holds in $\Class$ for every $k\ge d$ and the toric ideals of
members of $\Class$ are generated in degree at most $d$.
\end{theorem}

For $k\ge4$ a counterexample $M$ to $\B_k$ gives counterexamples
to $\B_{k-1}$ and $\B_{k-2}$ as restrictions of $M|Z$ and $M/Z$,
respectively, for a suitable set $Z$. Their ranks add up to at most
the original rank.
This leads to a Fibonacci bound. Let
$F_1=F_2=1$, $F_{k+2}=F_{k+1}+F_k$ and $\varphi=(1+\sqrt5)/2$.

\begin{theorem}\label{thm:log}
Every $k$-pair of rank less than $2F_{k+1}$ has a common basis.
For a matroid $M$ with $d=\min\{r(M),r(M^*)\}\ge2$, the ideal $I_M$
is generated in degree at most
\[
             \min\{k\ge2:2F_{k+1}>d\}\ \le\ \lceil\log_\varphi d\rceil .
\]
\end{theorem}

Here $r(M)$ is the rank of $M$ and $M^*$ is its dual. The first
author proved $\B_k$ in rank $r$ for $k\ge2^{r-1}+1$ and bounded
the generating degree by $(r+3)!$
\cite[Proposition~2.7 and Theorem~3.2]{Lason}. Ercan obtained linear
bounds for both problems~\cite[Theorems~12.1 and~10.4]{Ercan}.
We use his small-rank results to start the recurrence.

We also prove that a half-integral common basis always exists
(Theorem~\ref{thm:fractional}). We construct it from a path in a
bipartite graph defined by two chains of sets. The endpoints are the
only vertices whose degrees are not divisible by $k$.

For Gr\"obner bases we use the
lexicographic order of the bases induced by an order of the elements.
To decrease a monomial it suffices to prescribe an initial segment
of one basis. The least flats obstructing successive attempts form a chain,
giving the sharp degree bound $r+1$ (Theorem~\ref{thm:groebner}).
Finally, we show that a truncation to rank $r$ has
a minimal generator of degree $k\ge3$ precisely when some restriction
to a flat of rank $r$ does (Theorem~\ref{thm:truncation}).

\section{Partitions into bases}

\subsection*{Fibers}
The \emph{fiber} of a monomial $u\in S_M$ consists of the monomials
with the same image as $u$. Its \emph{multidegree} is the vector
$\alpha=(\alpha_e)_{e\in E}$ of exponents of the $x_e$ in this image.
Within a fiber join monomials that have a common variable. We recall
the argument of Blasiak~\cite{Blasiak} and the first author
\cite[Proposition~2.2]{Lason}, cf.~\cite{DS}.

\begin{lemma}\label{lem:fibers}
For $k\ge3$, $I_M$ has a minimal homogeneous generator of degree $k$
if and only if some fiber of degree $k$ is disconnected.
In a class closed under rank-preserving deletions and adding parallel
elements, the absence of such generators is equivalent to $\W_k$.
\end{lemma}

\begin{proof}
The ideal is spanned by differences of monomials in the same fiber.
In degree $k$ the part generated in smaller degrees is spanned by the
differences with a common factor. In each fiber their span consists
of the linear combinations whose coefficients sum to zero on each
component. This proves the first assertion.

For a nonempty fiber of degree $k$ replace each $e$ by $\alpha_e$
labelled parallel copies, deleting $e$ if $\alpha_e=0$. Denote the
resulting matroid by $M^\alpha$. Its rank is unchanged, since the
support contains a basis and no loop. Forgetting the labels maps
the partitions of its ground set into $k$ bases onto the fiber.
An edge projects to an edge or a vertex, and every edge lifts by
using the same copies for a shared basis. Two lifts of the same
monomial differ by permutations of the copies of each element.
Transposing two copies leaves $k-2\ge1$ bases fixed. Thus the
components correspond. Conversely, the $k$-base graph of $M$ itself
is the graph of the fiber with all multiplicities one, when nonempty.
\end{proof}

Complementing every basis identifies the fibers for $M$ with those
for $M^*$, replacing each multiplicity $\alpha_e$ in degree $k$ by
$k-\alpha_e$. This identifies the two ideals up to renaming variables.
In particular $I_M=0$ if the rank or corank is at most one.

\subsection*{Two deletions}
We use $r_M(S)$ and $\cl_M(S)$ for the rank and closure of a set
$S$, omitting the subscript when it is clear. Recall the matroid
partition theorem~\cite{Edmonds},
\cite[Theorem~1c]{EF}. Given matroids $M_1,\ldots,M_k$
on $E$, a set $S\subseteq E$ is a disjoint union of sets independent
in $M_1,\ldots,M_k$, respectively, if and only if
\begin{equation}\label{eq:union}
                 |S\cap X|\le\sum_{i=1}^k r_{M_i}(X)
                 \qquad(X\subseteq E).
\end{equation}
These sets $S$ are the independent sets of the union matroid. We
write $kM$ for the union of $k$ copies of $M$.

If $S$ is a disjoint union of $k$ independent sets of $M$, call
$X$ \emph{tight for $S$} when $|S\cap X|=k\,r_M(X)$. Tight sets
are closed under unions and intersections by submodularity.
Each of the $k$ sets then meets $X$ in a basis of $M|X$, by counting.
If they are bases of $M$, their differences with $X$ are bases of
$M/X$.

\begin{proposition}\label{prop:cycle}
Let $k\ge2$. If the $(k+1)$-base graph of $M$ is nonempty and
disconnected, some minor of $M$ is a $k$-pair without a common basis.
\end{proposition}

\begin{proof}
A basis occurring in a partition into $k+1$ bases is called
\emph{complementary}. All partitions containing it belong to one
component, which we call the component of the basis. Choose complementary
bases $A,C$ in different components minimizing $m=|A\setminus C|$.
Put
\[
 X=A\setminus C,\quad Y=C\setminus A,\quad
 S=E\setminus A,\quad T=E\setminus C .
\]
Then $S,T$ are bases of $kM$. On $X\sqcup Y$ draw the arcs
\[
\begin{array}{lll}
 x\longrightarrow y &\text{if } S-y+x\text{ is a basis of } kM,
    & x\in X,\ y\in Y,\\
 y\longrightarrow x &\text{if } A-x+y\text{ is a basis of } M,
    & x\in X,\ y\in Y .
\end{array}
\]
Every vertex has an outgoing arc by basis exchange with $T$ or $C$.
Take a shortest directed cycle. There is no other arc between its
vertices, since such an arc would shorten the cycle.

We can make all exchanges on the cycle simultaneously in both
matroids. Indeed, the fundamental circuit of each entering element
meets the elements to be removed only in its successor on the cycle.
Thus this circuit is still present when we make the exchange, in any
order. We obtain a complementary basis $A'$ by replacing the elements
of $X$ on the cycle by those of $Y$ on it. If the cycle has length
$2s<2m$, then
\[
                   |A'\setminus A|=s,\qquad |A'\setminus C|=m-s .
\]
By minimality $A'$ would be in the component of both $A$ and $C$.
Hence the cycle uses all vertices. In particular its arcs from $X$
to $Y$, say $x_i\to y_i$ for $1\le i\le m$, are the only arcs in
this direction.

Every set tight for $S$ containing $x_i$ also contains $y_i$, by
\eqref{eq:union} for $S-y_i+x_i$. For $j\ne i$ the set $S-y_j+x_i$
violates \eqref{eq:union}, so there is a set tight for $S$ containing
$x_i$ and missing $y_j$. Thus the least tight set containing $x_i$
meets $X\cup Y$ in precisely $x_i,y_i$. Taking successive unions of
these least sets and using $E$ as the last term gives a chain
\[
 \varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_m=E,
 \qquad (F_i\setminus F_{i-1})\cap(X\cup Y)=\{x_i,y_i\}.
\]
It is tight for $T$ as well, since $S$ and $T$ meet each $F_i$
in the same number of elements.

Consequently, on $H_i=F_i\setminus F_{i-1}$ both $S\cap H_i$ and
$T\cap H_i$ partition into $k$ bases of $(M|F_i)/F_{i-1}$. They
differ only in $x_i,y_i$. Restricting this minor to their union
gives a $k$-pair. If all these pairs had a common basis, we could
choose the two partitions in each block with a common first basis.
Uniting the bases with the same index along the chain gives partitions
of $S$ and $T$ into bases of $M$, by the definition of contraction.
Their first bases coincide. Adjoining $A$ and $C$, respectively,
contradicts our choice of components.
\end{proof}

For $m=1$ we simply lift an exchange of complementary bases as in
\cite[Proposition~2.6]{Lason} and \cite[Proposition~13.15]{Ercan}.
Using a whole cycle removes the connectivity assumption on
complementary bases in~\cite{Lason}.

A class is \emph{closed under triangle completion} if any two
nonparallel nonloops $x,y$ of a member can be extended to a circuit
$\{x,y,z\}$ by adding an element $z$ within the class. For arbitrary
matroids one may take the principal extension on the line spanned
by $x,y$~\cite{Oxley}. This operation preserves rank. Matroids
representable over a fixed field are also closed under triangle
completion, since we can use
the sum of the two representing vectors for $z$.

\begin{proposition}\label{prop:triangle}
For $k\ge3$, $\W_k$ implies $\B_k$ in every class closed under
restrictions and triangle completion.
\end{proposition}

\begin{proof}
Suppose a $k$-pair on $U\sqcup\{x,y\}$ has no common basis.
The marks $x,y$ are nonloops and cannot be parallel, since then
one could substitute one for the other. Complete them to a triangle
and restrict to $U+z$. The rank $r$ is unchanged since $U$ contains
a basis.

Take an independent $(r-1)$-set $I\subseteq U$ such that
$U\setminus I$ partitions into $k-1$ bases. At most one of $I+x$
and $I+y$ is a basis, or we could use the same remaining bases.
Since a flat containing two elements of the triangle contains the
third, $I+z$ is a basis precisely when exactly one of $I+x,I+y$
is a basis.

Thus each partition of $U+z$ into $k$ bases admits a unique replacement
of $z$ by $x$ or $y$, and both replacements occur. Adjacent partitions
admit the same replacement. Indeed, a shared basis containing $z$
determines the replacement, and a shared basis avoiding $z$ would
otherwise be common to the original pair. This contradicts $\W_k$.
\end{proof}

\begin{corollary}\label{cor:three}
Let $\Class$ be closed under minors, adding parallel elements and
triangle completion. In $\Class$, with any upper bound on rank or
none, quadratic generation, generation of cubics by quadrics and
$\W_3$ are equivalent. Each implies $\B_k$ for every $k\ge3$.
If $\Class$ is also closed under adding coloops, the two tests in
Theorem~\ref{thm:three}\textup{(ii)--(iii)} suffice in the top rank
alone whenever the bound is finite.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:three} and Theorem~\ref{thm:three}]
The first three operations preserve any rank bound. Throughout the
resulting class Propositions~\ref{prop:triangle} and~\ref{prop:cycle}
give
\[
                 \W_3\ \Longrightarrow\ \B_3\
                 \Longrightarrow\ \W_4\ \Longrightarrow\ \B_4\
                 \Longrightarrow\ \cdots .
\]
Lemma~\ref{lem:fibers} gives quadratic generation. This implies the
assertion about cubics, which in turn gives $\W_3$ by the same lemma.

If we can add coloops, raise the rank to $r$ by adding coloops,
each with two new parallel copies. Every partition into three bases
lifts by distributing each new triple among the bases. Deleting the
new triples takes adjacent partitions to equal or adjacent partitions. Thus $\W_3$ in rank
$r$ suffices. So does the cubic condition in that rank, since it
implies $\W_3$ there. Taking all matroids proves the theorem.
\end{proof}

If $\Class$ satisfies all the closure assumptions of
Corollary~\ref{cor:three} and is closed under duality, a member $M$
whose ideal is not generated by quadrics gives a matroid in $\Class$
of rank $\min\{r(M),r(M^*)\}$ with a disconnected nonempty $3$-base
graph. Indeed, apply the top-rank criterion to the smaller of the two
ranks. The corresponding fiber gives a minimal cubic generator.

\section{The least rank of a counterexample}

Call a $k$-pair \emph{bad} if it has no common basis. For $k\ge4$
we find smaller bad pairs in two disjoint minors.

\begin{theorem}\label{thm:nesting}
Let $(M;x,y)$ be a bad $k$-pair, $k\ge3$. There is a set $Z$ containing
$y$ and missing $x$ such that
\begin{enumerate}
\item some restriction of $M|Z$ is a bad $(k-1)$-pair,
\item $r(M/Z)\ge1$ and, for $k\ge4$, some restriction of $M/Z$
is a bad $(k-2)$-pair.
\end{enumerate}
\end{theorem}

We find $Z$ by following exchanges from $y$ to $x$. To prove
\textup{(ii)} we shorten the beginning of a path, and to prove
\textup{(i)} we shorten its end.

\subsection*{Exchange paths}
We recall a standard argument from matroid partition~\cite{Edmonds},
cf.~\cite[Theorem~10.1]{Ercan}. Let $A_1,\ldots,A_k$ be disjoint
bases of $M$. Give $A_i$ color $i$.
Draw an arc $u\to v$ of color $i$ if $u\notin A_i$, $v\in A_i$
and $A_i-v+u$ is a basis. For a set $J$ of colors put
$S_J=\bigcup_{i\in J}A_i$. A $J$-path uses only colors in $J$.
Paths of length zero are allowed.

If no arc of color $i$ leaves $Z$, then $A_i\cap Z$ spans $Z$.
Indeed, for each $u\in Z\setminus A_i$ the fundamental circuit of
$u$ in $A_i+u$ lies in $(A_i\cap Z)+u$. Conversely, if $A_i\cap Z$
spans $Z$, no such arc leaves $Z$. In this case $A_i\cap Z$ and
$A_i\setminus Z$ are bases of $M|Z$ and $M/Z$, respectively.
Exchanges within either side are precisely those in the corresponding
minor. In particular changing one piece to another basis of its minor
preserves the arcs within the other side.

\begin{lemma}\label{lem:paths}
For $u\notin S_J$ and $v\in S_J$ there is a $J$-path from $u$ to $v$
if and only if $S_J-v+u$ partitions into $|J|$ bases.
\end{lemma}

\begin{proof}
If $v$ is not reachable, the set $X$ reachable from $u$ has no
outgoing arc of a color in $J$. Hence $|S_J\cap X|=|J|\,r(X)$,
and $S_J-v+u$ has one element too many in $X$.

Otherwise take a shortest $J$-path. In each color separately perform
its exchanges in reverse order along the path. The fundamental circuit
of each entering element avoids all later heads of that color, since
an arc to such a head would shorten the path. So this circuit remains
present until the exchange is made. The resulting bases are disjoint
and have union $S_J-v+u$, as every intermediate vertex leaves one
basis and enters another.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nesting}]
Partition $E-y$ into bases $A_1,\ldots,A_k$. By Lemma~\ref{lem:paths}
there is a path from $y$ to $x$. Every such path uses all colors.
Indeed, if it avoided color $i$, the lemma applied to the other
colors would give partitions sharing $A_i$.

Choose $k-2$ colors $J$ including the color of $x$. Put
\[
 Z=\{u\in E:\text{there is no $J$-path from $u$ to $x$}\}.
\]
Thus $y\in Z$, $x\notin Z$, and no arc of a color in $J$ leaves $Z$.
For $i\in J$ the pieces of $A_i$ inside and outside $Z$ are bases of
$M|Z$ and $M/Z$. In particular $r(M/Z)\ge1$ since $x$ lies in one
of the outside pieces.

\smallskip\noindent
\emph{The contraction.}
Choose the partition and $J$ so that the distance from $y$ to
$E\setminus Z$ in the full digraph is as small as possible.
For $k=3$ we already have (ii). Suppose $k\ge4$ and let $u\to v$
be the last arc of a shortest path from $y$ to $E\setminus Z$.
Its color $c$ is outside $J$. In $M/Z$ put
\[
                         S=\bigcup_{i\in J}(A_i\setminus Z).
\]
We have $x\in S$, $v\notin S$. A $J$-path from $v$ to $x$ stays
outside $Z$, so $S-x+v$ partitions into $k-2$ bases of $M/Z$.
This gives a $(k-2)$-pair on $S+v$.

If the pair had a common basis $D$, repartition $S$ using $D$,
giving it some color $b\in J$. Keep the pieces inside $Z$ and
all bases of colors outside $J$ unchanged. Since $D$ also occurs
in a partition of $S-x+v$, Lemma~\ref{lem:paths} in $M/Z$ gives
a $(J\setminus\{b\})$-path from $v$ to $x$. Prepending the unchanged
arc $u\to v$ shows that $u$ reaches $x$ using the $k-2$ colors
$(J\setminus\{b\})\cup\{c\}$, which include the new color of $x$.
The old path from $y$ to $u$ survives, since it is inside $Z$.
This contradicts minimality of the distance and proves (ii).

\smallskip\noindent
\emph{The restriction.}
Fix the resulting $Z$ and $J$. Vary the partition of $E-y$,
requiring for $i\in J$ that $A_i\setminus Z$ stay fixed and
$A_i\cap Z$ remain a basis of $M|Z$. Every element outside $Z$
still reaches $x$ by a $J$-path. Name the two remaining colors $c,d$
and let $L$ be the set reachable from $y$ using $J\cup\{c\}$.
Then $L\subseteq Z$, since otherwise a path from $y$ to $x$ would
avoid $d$.

Among these partitions and the two choices of $c$ minimize the
distance from $L$ to $x$ in the full digraph. The first arc $u\to v$
of a shortest such path has color $d$, and the rest of the path
stays outside $L$. If $u=y$, interchanging the roles of $c,d$ puts
$v$ into the reachable set and shortens the distance. Thus $u\ne y$.

No arc with color in $J\cup\{c\}$ leaves $L$. The pieces of these
colors inside $L$ are therefore $k-1$ bases of $M|L$, with union
$T$, say. We have $u\in T$, as $u$ was reached by an arc of one of
these colors. By Lemma~\ref{lem:paths} in $M|L$, $T-u+y$ also
partitions into $k-1$ bases. We claim the pair on $T+y$ is bad.

Otherwise repartition $T$ giving a common basis color $c$. Leave all
pieces outside $L$ and the whole basis of color $d$ fixed. This is
an allowed change, since replacing a basis of $M|L$ by another
preserves the basis property inside $Z$. Removing the common basis
from both partitions shows that $y$ now reaches $u$ by a $J$-path
in $L$. The arc $u\to v$ survives, as do the subsequent arcs outside
$L$. Interchanging the roles of $c,d$ now puts $v$ into the reachable
set, again shortening the distance. This proves (i) for the same $Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
By Theorem~\ref{thm:nesting}(i), every bad $k$-pair with $k>d$
has a restriction which is a bad $d$-pair. Thus $\B_d$ implies
all $\B_k$ for $k\ge d$ already in a class closed under restrictions.
For a minor-closed class Proposition~\ref{prop:cycle} now gives
$\W_j$ for every $j>d$. Closure under adding parallel elements
allows us to apply Lemma~\ref{lem:fibers}.
\end{proof}

For a single matroid $M$ it follows that $I_M$ is generated in
degree at most $d$ if no minor of a parallel extension of $M$ is a
bad $d$-pair. Indeed, these minors form a class as in
Theorem~\ref{thm:one}, since one may add a parallel copy before
taking the minor.

For a minor-closed class $\Class$ let $h_k(\Class)$ be the least
rank of a bad $k$-pair in $\Class$, or $\infty$ if there is none.
Set $h_1(\Class)=1$. Adding the ranks in Theorem~\ref{thm:nesting}
gives
\begin{equation}\label{eq:fib}
           h_k(\Class)\ge h_{k-1}(\Class)+h_{k-2}(\Class)
           \qquad(k\ge3).
\end{equation}
Since a $2$-pair of rank one has the common basis $U$, we obtain
$h_k(\Class)\ge F_{k+1}$ without any further input.

\begin{proof}[Proof of Theorem~\ref{thm:log}]
Take $\Class$ to be the class of all matroids and write
$h_k=h_k(\Class)$. Ercan's small-rank results
\cite[Corollary~13.8]{Ercan} give $h_2\ge4$ and $h_3\ge6$.
In fact $h_2=4$ by Kang's example~\cite{Kang}
(Example~\ref{ex:kang}). Now \eqref{eq:fib}
gives $h_k\ge2F_{k+1}$ for $k\ge2$. By duality we may assume
$r(M)=d$. Apply Theorem~\ref{thm:one} to all matroids of rank at most
$d$ with $k$ the least integer $\ge2$ such that $2F_{k+1}>d$.
For every $j\ge2$ we have $F_{j+1}\ge\varphi^{j-1}$ by induction,
so $2F_{j+1}>\varphi^j$. Thus $j=\lceil\log_\varphi d\rceil$ suffices.
\end{proof}

For instance, $h_4\ge10$, $h_5\ge16$ and $h_6\ge26$. Thus degree
four suffices for $d\le9$, five for $d\le15$ and six for $d\le25$. For $d\le5$ Ercan
proved quadratic generation~\cite[Theorem~13.1]{Ercan}. Does $\B_3$
hold for all matroids? This would imply generation in degree at most
three and $\B_k$ for all $k\ge3$.

\section{Half-integral common bases}

Write $\one_S$ for the indicator of $S$ and $p(S)=\sum_{e\in S}p_e$.
The \emph{base polytope} $P(M)$ is the convex hull of the indicators
of the bases of $M$. By Edmonds' theorem~\cite{EdmondsPoly},
\[
        P(M)=\{p\in\mathbb R^E:p(E)=r(M),\
                  p(S)\le r_M(S)\text{ for } S\subseteq E\}.
\]
By~\eqref{eq:union}, $\one_S\in mP(M)$ exactly when $S$ partitions
into $m$ bases, for every integer $m\ge1$.

\begin{theorem}\label{thm:fractional}
Every $k$-pair on $E=U\sqcup\{x,y\}$ admits bases $B_1,B_2\subseteq U$,
possibly equal, such that $p=\tfrac12(\one_{B_1}+\one_{B_2})$ satisfies
\begin{equation}\label{eq:fractional}
 p\in P(M|U),\qquad \one_{U+x}-p,\ \one_{U+y}-p\in(k-1)P(M),
\end{equation}
where $p$ is extended by zero at $x,y$. For $k\ge3$ the bases
$B_1,B_2$ can be chosen disjoint.
\end{theorem}

The integral solutions of \eqref{eq:fractional} are exactly the
indicators of common bases. For $k=2$ the two bases in the theorem
necessarily meet, since $|U|=2r(M)-1$.

\begin{example}[Kang~\cite{Kang}]\label{ex:kang}
Let $a_1,a_2,a_3,y$ be a basis of $\mathbb F_2^4$, put
$u=a_1+a_2+a_3$ and let $x$ be a second copy of $u$. Take
\[
           U=\{u\}\sqcup P_1\sqcup P_2\sqcup P_3,\qquad
           P_i=\{a_i,a_i+y\}.
\]
A transversal $\{a_i+\varepsilon_i y:1\le i\le3\}$ of the three
pairs forms a basis with $y$, and forms one with $u$ or $x$ precisely
when $\sum_i\varepsilon_i$ is odd. Thus an odd transversal with $u$
and its complement in the three pairs with $y$ partition $U+y$ into
bases. For $U+x$ use $P_1\cup\{a_2,u\}$ and $P_3\cup\{a_2+y,x\}$.

If $D$ were a common basis, $U\setminus D$ would form a basis with
either mark. Hence it avoids $u$ and meets each $P_i$ at most once.
It and its complementary transversal would both have to be odd,
which is impossible. Yet $p_u=1$ and $p_e=1/2$ elsewhere on $U$
solve \eqref{eq:fractional}. Indeed, adjoining $u$, $x$ or $y$ to
the four odd transversals and averaging their indicators gives the
three vectors in~\eqref{eq:fractional}, respectively.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:fractional}]
For $S\subseteq U$ and $z\in\{x,y\}$ put
\[
           s(S)=k\,r_M(S)-|S|,\qquad
           c_z(S)=
           \begin{cases}
           1&\text{if }z\in\cl_M(S),\\
           0&\text{otherwise}.
           \end{cases}
\]
Since $U+z$ partitions into $k$ bases, $s(S)\ge c_z(S)$. Also
$s(U)=c_z(U)=1$, as $U$ contains a basis. For $p\in P(M|U)$ the
two remaining conditions in~\eqref{eq:fractional} amount to
\begin{equation}\label{eq:slack}
       r_M(S)-p(S)\le s(S)-c_z(S)
       \qquad(S\subseteq U,\ z=x,y).
\end{equation}
Indeed, for $\one_{U+z}-p$ it suffices to check $S$ and $S+z$.
The stronger of these two rank inequalities is
$|S|-p(S)\le(k-1)r_M(S)-c_z(S)$.

We may assume that $s(S)\ge1$ for every nonempty $S\subseteq U$.
Otherwise take a nonempty $T$ with $s(T)=0$. Both partitions
split along $T$, giving a $k$-pair in $M/T$. By induction on $|U|$
choose two bases as in the theorem for that pair. Extend them by
two different parts of a partition of $T$ into $k$ bases of $M|T$.
Let $q$ be the average of the indicators of these two parts. Then
$q\in P(M|T)$ and $\one_T-q\in(k-1)P(M|T)$, by averaging the two
complementary sums of $k-1$ basis indicators. This gives
\eqref{eq:fractional} since any basis of the
restriction combines with any basis of the contraction. Disjointness
is preserved.

Call $r_M(S)-|B\cap S|$ the deficit of a basis $B$ on $S$.
We shall partition a multiset on $U$ into $k$ bases whose total
deficit on each $S$ is at most twice the right hand side of
\eqref{eq:slack}. With multiplicities $1+\lambda_e$ the total deficit
is $s(S)-\lambda(S)$. We therefore seek an integral vector $\lambda$ with
\begin{equation}\label{eq:sandwich}
       l_z(S)\le\lambda(S)\le s(S)\qquad(S\subseteq U,\ z=x,y),
       \qquad l_z=2c_z-s .
\end{equation}
The upper bound is submodular and the two lower bounds are
supermodular, since
\[
                 l_z(S)=|S|-(k-2)r_M(S)-2r_{M/z}(S).
\]
We have $l_z(S)\le1$, with equality precisely when $s(S)=1$
and $S$ spans $z$.

Choose maximal chains of sets on which $l_x$ and $l_y$, respectively,
equal one. Prepending the empty set to each, write them as
\[
 \varnothing=X_0\subsetneq X_1\subsetneq\cdots\subsetneq X_m=U,\qquad
 \varnothing=Y_0\subsetneq Y_1\subsetneq\cdots\subsetneq Y_n=U .
\]
Form a bipartite multigraph whose vertices are the rows
$X_i\setminus X_{i-1}$ and the columns $Y_j\setminus Y_{j-1}$.
Each $e\in U$ gives an edge joining its row to its column. Every
nonempty set in either chain has size $-1$ modulo $k$. Thus only
the first row and first column have degree $-1$ modulo $k$, and all
other degrees are divisible by $k$. In each component the row degrees
and the column degrees have the same sum. Hence the first row and
first column are in the same component. Take a simple path between
them. Give its edges alternating values $+1,-1,\ldots,+1$ and the
other edges value zero. These are the coordinates of $\lambda$.

For row $i$ put $A=X_{i-1}$. We claim that every
$T\subseteq X_i\setminus A$ satisfies
\begin{equation}\label{eq:row}
       l_x(A\cup T)-l_x(A)\le\lambda(T)\le s(A\cup T)-s(A).
\end{equation}
For $T$ empty or the whole row both inequalities are equalities,
since the first row has sum one and all others have sum zero.
Otherwise $l_x(A\cup T)\le0$ by maximality of the chain.
In the first row we have $0\le\lambda(T)\le1$ and $s(T)\ge1$.
In every later row $A$ already spans $x$, so $l_x(A)=s(A)=1$ and
\[
                       s(A\cup T)=2-l_x(A\cup T)\ge2 .
\]
As the path visits the row at most once, $-1\le\lambda(T)\le1$,
proving~\eqref{eq:row}.

For arbitrary $S\subseteq U$ take $T=S\cap(X_i\setminus A)$.
Replacing $A$ by $S\cap A$ in~\eqref{eq:row} can only decrease
the lower bound and increase the upper bound, by supermodularity
and submodularity, respectively. Summing over the rows gives
$l_x(S)\le\lambda(S)\le s(S)$. The same argument for columns gives
$l_y(S)\le\lambda(S)$, proving~\eqref{eq:sandwich}.

Now give each $e\in U$ exactly $1+\lambda_e$ copies. In row $i$
the upper bound in~\eqref{eq:row} says
\[
         |T|+\lambda(T)\le k\,r_{(M|X_i)/X_{i-1}}(T),
\]
with equality on the whole row. Thus the copies in the row partition
into $k$ bases of this minor by~\eqref{eq:union}, using parallel
copies for repeated elements. At most one element occurs twice in
each row, since the path is simple. Order the bases in the row so
that the first contains one copy of this element if it exists.

Uniting the bases with the same index along the chain and forgetting
copies gives $k$ bases of $M|U$, all but the first pairwise disjoint.
Choose two positions, avoiding the first if $k\ge3$, and denote
the chosen bases by $B_1,B_2$. Put $p=\tfrac12(\one_{B_1}+\one_{B_2})$.
Since every basis has nonnegative deficit on $S$,
\[
           2\bigl(r_M(S)-p(S)\bigr)
             \le s(S)-\lambda(S)\le 2\bigl(s(S)-c_z(S)\bigr).
\]
This is~\eqref{eq:slack}, as required.
\end{proof}

\section{Gr\"obner bases}

Order $E$ linearly. For distinct bases write $A\lexlt B$ if
$\min(A\triangle B)\in A$. Order the variables by $y_A<y_B$ for
$A\lexlt B$ and let $\prec$ be the degree reverse lexicographic
order. Thus among two monomials of equal degree the smaller one has
larger exponent at the smallest variable where their exponents differ.

\begin{theorem}\label{thm:groebner}
For every ordering of the elements of a matroid of rank $r\ge1$,
the reduced Gr\"obner basis of $I_M$ with respect to $\prec$ has
degree at most $r+1$. For each $r\ge2$ equality is attained by a
graphic matroid with a suitable order of its elements.
\end{theorem}

For arbitrary orders of the variables Ercan's sharp bound for degree
reverse lexicographic orders is $\binom{d+1}{2}$ for
$d=\min\{r(M),r(M^*)\}\ge2$~\cite[Theorem~D]{Ercan}. His argument
inserts a whole prescribed basis. In our order, once we have fixed
the elements of a basis below the first difference, it suffices to
insert one new element. We adapt the proof of
\cite[Theorem~16.2]{Ercan} to this situation.

\begin{lemma}\label{lem:insert}
Let $A_1,\ldots,A_n$ partition the ground set of a rank-$r$ matroid
into bases. Suppose $K\subseteq A_1$, $c\in A_2$, and $K+c$ is
contained in a basis in some such partition. Then one can obtain
such a basis by repartitioning at most $r+1$ of the given bases.
\end{lemma}

\begin{proof}
Put $L=K+c$. For $J\subseteq\{1,\ldots,n\}$ containing $1,2$ let
$V_J=(\bigcup_{i\in J}A_i)\setminus L$. To insert $L$ using the
bases indexed by $J$ we must partition $V_J$ into an independent set
of $M/L$ and $|J|-1$ independent sets of $M$. The sizes force all
parts to be bases of their respective matroids. By \eqref{eq:union}
the criterion is
\[
  \Delta_J(X)=|V_J\cap X|-r_M(X\cup L)+|L|-(|J|-1)r_M(X)\le0
                       \qquad(X\subseteq E).
\]
Indeed, it suffices to check subsets of $V_J$, and the other
inequalities follow by monotonicity of rank. It also suffices to
check flats of $M$, since taking closure cannot decrease $\Delta_J$.

The crucial observation is that $\Delta_J\le1$. In fact
\[
       |(A_1\setminus K)\cap X|\le r_M(X\cup L)-|K|,
\]
and every other basis contributes at most $r_M(X)$ elements.
The integer-valued function $\Delta_J$ is supermodular, with value
zero on $\varnothing$ and $E$. Hence if insertion fails, the flats
violating the criterion all attain the maximum one and are closed
under intersection. Their least member $F$ has rank between one and
$r-1$, since $M$ is loopless.

Start with $J=\{1,2\}$. As insertion is possible using all bases,
some $i\notin J$ satisfies $|A_i\cap F|<r_M(F)$. Adding $i$ to $J$
decreases $\Delta_J(F)$ and cannot increase $\Delta_J$ on any set.
Thus if a violating flat remains, the least one strictly contains
$F$. Its rank increases, so at most $r-1$ additions suffice.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{thm:groebner}]
A monomial is \emph{standard} if it lies outside the initial
ideal $\initial_\prec(I_M)$. This holds precisely when it is least
in its fiber.
Indeed, a smaller monomial gives a binomial with the given leading
monomial. Conversely, in each fiber the coefficients of a polynomial
in $I_M$ sum to zero. Thus its leading monomial has a smaller monomial
in the same fiber. The reduced Gr\"obner basis therefore consists of
$u-\bar u$, where $u$ runs over the minimal monomial generators of
$\initial_\prec(I_M)$ and $\bar u$ is least in its fiber.

Fix such a generator $u$. It has no common variable with $\bar u$,
since cancelling one would contradict minimality. Let $y_B$ and $y_D$
be the smallest variables dividing $u$ and $\bar u$, respectively.
Then $D\lexlt B$. Put
\[
              c=\min(B\triangle D)\in D\setminus B,\qquad
              K=\{e\in B:e<c\}.
\]
Every basis containing $K+c$ precedes $B$.

Suppose $\deg u>r+1$, and let $\alpha$ be its multidegree.
Lift $u,\bar u$ to partitions in $M^\alpha$ as in
Lemma~\ref{lem:fibers}, choosing the same copies of $K$ in the lifts of
$B,D$. Label the lift of $B$ first and the basis containing the chosen
copy of $c$ in the partition for $u$ second. Lemma~\ref{lem:insert}
repartitions at most $r+1$ bases to produce a basis containing the
chosen copies of $K+c$. Forgetting copies, the product of the
repartitioned factors has decreased, since one new variable precedes
$y_B$. The original product of these factors is therefore a
nonstandard divisor of $u$. By minimality it equals $u$, a contradiction.
\end{proof}

\subsection*{Sharpness}
Take a multigraph on $0,1,\ldots,r$ whose edges are the disjoint
union of the following $r+1$ spanning trees. Write $ij$ for an edge
with endpoints $i,j$, keeping parallel edges distinct.
\begin{align*}
 B&=\{b_i=0i:1\le i\le r\},\\
 C&=\{a_i=0i:1\le i<r\}\cup\{c=1r\},\\
 T_j&=\{0i:1\le i\le r,\ i\ne j\}\cup\{j(j+1)\}
                 &&(1\le j<r).
\end{align*}
Order the edges by
\[
        b_2<\cdots<b_r<c<b_1<a_1<\cdots<a_{r-1},
\]
followed by the edges of $T_1,\ldots,T_{r-1}$ in successive blocks.
In the cycle matroid the only basis preceding $B$ is
$D=B-b_1+c$. We show that
\[
                     u=y_B y_C\prod_{j=1}^{r-1}y_{T_j}
\]
is a minimal generator of the initial ideal.

For $1\le j<r$ the edges with both endpoints in $\{0,\ldots,j\}$
have rank $j$. Among the original trees each except $T_j$ has $j$ such edges,
while $T_j$ and $D$ have $j-1$. Thus a subfamily whose union can be
repartitioned using $D$ must contain $T_j$. Otherwise the remaining
trees would have to contain more than $j$ such edges on average.
It must also contain $B$ and $C$ to supply $D$.

Conversely, removing $D$ from the entire graph leaves exactly $rj$
edges on $\{0,\ldots,j\}$ for every $j=1,\ldots,r$, including $r^2$
edges in total. Thus for each $j$ exactly $r$ remaining edges have
larger endpoint $j$. Distribute them among $r$ sets, one to each.
Each set is a spanning tree since every nonzero vertex is joined to
a smaller one. This partition with $D$ gives a smaller monomial in
the fiber of $u$.

Every subproduct of $y_C\prod_j y_{T_j}$ is standard. Indeed, the
first tree present consists of the $r$ smallest edges of the union.
A smaller monomial would have to contain this tree too, and we can
cancel and repeat. In a proper subproduct of $u$ containing $y_B$
the same reasoning starts with $B$, since $D$ cannot occur in its
fiber. Thus every proper divisor of $u$ is standard, as required.
\qed

By Blasiak's theorem~\cite{Blasiak} the ideals in these examples
are generated by quadrics. It would be interesting to know whether
every matroid toric ideal has a Gr\"obner basis of bounded degree,
independent of rank, for some choice of monomial order. A bound of
two is impossible even for the Fano matroid~\cite{Backman,DeLoera}.

\begin{corollary}
Let $d=\min\{r(M),r(M^*)\}$. For some degree reverse lexicographic
order $I_M$ has a Gr\"obner basis of degree at most $d+1$. The
graded Betti numbers of $I_M$ as an $S_M$-module satisfy
\[
                         \beta_{i,j}(I_M)=0\qquad(j>(d+1)(i+1)).
\]
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:groebner} for the smaller of the two ranks,
transporting the order by complementation if necessary. The cases
$d\le1$ are trivial. The Taylor resolution gives the asserted vanishing
for the initial ideal, hence also for $I_M$ by semicontinuity under
Gr\"obner degeneration, as in~\cite[Corollary~3.5]{Lason}.
\end{proof}

\section{Truncation}

The truncation $T_rN$ of a matroid $N$ to rank $r\le r(N)$ has as
bases the independent $r$-sets of $N$. Truncation creates no new
degrees of minimal generators above two, in the following precise sense.

\begin{theorem}\label{thm:truncation}
Let $1\le r\le r(N)$ and $k\ge3$. Then $I_{T_rN}$ has a minimal
generator of degree $k$ if and only if $I_{N|F}$ does for some flat
$F$ of $N$ of rank $r$.
\end{theorem}

We first allow one part of a partition to have one extra element.
This makes it possible to move elements one at a time.

\begin{lemma}\label{lem:colorings}
Let $L_1,\ldots,L_k$ be loopless matroids on $E$ such that
\[
                    |X|<\sum_i r_{L_i}(X)
                    \qquad(\varnothing\ne X\subseteq E).
\]
The ordered partitions $E=I_1\sqcup\cdots\sqcup I_k$ with $I_i$
independent in $L_i$, allowing empty parts, are connected by moves
transferring one element from one part to another.
\end{lemma}

\begin{proof}
We use a theorem of Hanaka, Iwamasa, Kobayashi, Okada and Saito
\cite[Theorem~3]{HIKOS}. If the union of two matroids has no coloops,
then pairs of disjoint bases, one of each matroid, are connected by
moves replacing an element of one basis by an element used by neither.

On $E\times\{1,\ldots,k\}$ take the direct sum of the $L_i^*$,
with $L_i^*$ on the $i$th copy, and the partition matroid whose
bases choose one copy of each $e\in E$. Such a choice gives a
partition $(I_i)$ by assigning $e$ to $i$ when $(e,i)$ is chosen.
It is disjoint from a basis of the direct sum precisely when each
$I_i$ is independent in $L_i$, by duality. Moves in the first
matroid preserve the partition and moves in the second transfer
one element.

To see that their union has no coloops, fix $(e,i)$. Add an element
$e'$ parallel to $e$ in $L_i$ and a loop in every other $L_j$.
The inequalities \eqref{eq:union} still hold by strictness for
nonempty subsets of $E$ and by $r_{L_i}(e')=1$ for the singleton.
In a resulting partition $e'$ belongs to part $i$. Removing it
gives a partition with $e\notin I_i$ and $I_i+e$ independent in
$L_i$. Extend $I_i+e$ and the other $I_j$ to bases in their
respective matroids. Their complements give a basis of the direct
sum disjoint from the chosen copies. Neither basis uses $(e,i)$,
so their union is a basis avoiding $(e,i)$.
\end{proof}

A \emph{quadratic move} repartitions two bases, keeping all others
fixed. For $k\ge3$ such a move preserves a basis.

\begin{lemma}\label{lem:strict}
Let $1\le r\le r(N)$. Suppose $E$ partitions into $k\ge2$ bases
of $T_rN$ and
$|X|<k\,r_N(X)$ for every nonempty $X\subseteq E$. Then all such
partitions are connected by quadratic moves.
\end{lemma}

\begin{proof}
The assertion is immediate for $k=2$. For $k\ge3$ apply
Lemma~\ref{lem:colorings} to $T_{r+1}N$ and $k-1$ copies of $T_rN$.
Indeed $r(N)>r$, and the sum of ranks on $X$ is $k\,r_N(X)$ for
$r_N(X)\le r$ and $kr+1>|E|$ otherwise.

Since $|E|=kr$, each intermediate partition is either balanced,
with all parts of size $r$, or has a long first part $A$ of size
$r+1$ and one short part $C$ of size $r-1$. We can balance it by
moving any $e\in A\setminus\cl_N(C)$ from $A$ to $C$. All choices
differ by a quadratic move. A transfer between an unbalanced and a
balanced partition is itself such a balancing.

It remains to consider a transfer between two unbalanced partitions.
It moves an element $a$ from a part $R$ of size $r$ to $C$.
Choose $e\in A\setminus\cl_N(C)$ such that $A-e+a$ is independent.
If $a\in\cl_N(A)$, the fundamental circuit of $a$ meets
$A\setminus\cl_N(C)$ since $a\notin\cl_N(C)$. Otherwise any such
$e$ works. Next choose $f\in A-e$ outside $\cl_N(R-a)$, possible
by rank. The following triples, with the other parts fixed, join
balancings on the two sides by quadratic moves.
\[
  (C+e,R,A-e),\quad (C+e,R-a+f,A-e-f+a),\quad(C+a,R-a+f,A-f).
  \qedhere
\]
\end{proof}

\begin{proposition}\label{prop:core}
Suppose $E$ partitions into $k\ge2$ bases of $T_rN$ with $r<r(N)$.
Let $Z$ be the largest subset of $E$ with $|Z|=k\,r_N(Z)$.
Intersecting each part with $Z$ induces a bijection on components
between the partitions of $E$ into $k$ bases of $T_rN$ and those of
$Z$ into $k$ bases of $N|Z$. This holds for quadratic moves and,
for $k\ge3$, for the $k$-base graphs.
\end{proposition}

\begin{proof}
We have $|X|\le k\,r_N(X)$ for all $X$ by the given partition.
The sets with equality are closed under union, so $Z$ exists.
Its rank $s$ is less than $r$, since otherwise $Z=E$ and $r(N)=r$.
In every partition each basis meets $Z$ in a basis of $N|Z$, and
the outside piece is a basis of $T_{r-s}(N/Z)$. Conversely any two
such pieces give a basis of $T_rN$. For nonempty $X\subseteq
E\setminus Z$ the strict inequality on $X\cup Z$ gives
$|X|<k\,r_{N/Z}(X)$. Hence the outside partitions are connected
by quadratic moves by Lemma~\ref{lem:strict}.

Every inside partition lifts by attaching the parts of any outside
partition. Moves project to moves or equal partitions, and lift by
keeping the outside pieces of unchanged bases. Two lifts of the
same partition are joined by first changing the outside partition
by quadratic moves and then permuting the outside pieces by
transpositions, also quadratic moves. This proves both assertions,
including the case $Z=\varnothing$, when the inside partition is
unique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:truncation}]
Every fiber of $N|F$ for a rank-$r$ flat $F$ is a fiber of $T_rN$,
so one direction follows from Lemma~\ref{lem:fibers}. Conversely let
a fiber of $T_rN$ of degree $k$ and multidegree $\alpha$ be
disconnected. If the support of $\alpha$ has rank $r$ in $N$, take
its closure as $F$.

Otherwise replace each $e$ in $N$ by $\alpha_e$ labelled copies,
deleting it when $\alpha_e=0$. The resulting $N^\alpha$ has rank
greater than $r$. The partitions
into $k$ bases of $(T_rN)^\alpha=T_r(N^\alpha)$ form a disconnected
$k$-base graph. Proposition~\ref{prop:core} gives a nonempty set
$Z$ of copies of rank $s<r$ whose partitions into $k$ bases of
$N^\alpha|Z$ form a disconnected graph. Let $S$ be the original
elements represented in $Z$ and let $\beta$ count their copies there.
By Lemma~\ref{lem:fibers} the corresponding fiber of $N|S$ is
disconnected.

Choose an independent $(r-s)$-set $A$ in $N/S$ and let
$F=\cl_N(S\cup A)$. In the degree-$k$ fiber of $N|F$ with
multidegree $\beta+k\one_A$ every basis contains $A$. Removing $A$
from each basis identifies this fiber with that of $N|S$ and preserves
adjacency in both directions. Hence $I_{N|F}$ has a minimal generator
of degree $k$.
\end{proof}

Consequently every positive-rank truncation of a graphic or regular
matroid, or of a binary matroid with neither a $P_9$ nor a $P_9^*$
minor, has a toric ideal generated by quadrics, by~\cite{Blasiak}
and~\cite[Theorem~A]{Ercan}. Here $P_9$ is represented over
$\mathbb F_2$ by the four unit vectors $e_1,\ldots,e_4$, their sum
$v$, the three vectors $v+e_i$ for $i\le3$ and $e_1+e_2$
\cite[\S6]{Ercan}.

A minor-minimal counterexample to quadratic generation cannot be a
proper truncation. Indeed, the flat
in Theorem~\ref{thm:truncation} would give a proper restriction which
is again a counterexample.

\section*{Acknowledgements}
Parts of the arguments were developed and checked with the help of
the AI systems Claude (Anthropic) and ChatGPT/Codex (OpenAI).

\renewcommand{\bibliofont}{\small}

\end{document}